\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}\newcommand{\Q}{\mathbb Q}\newcommand{\topk}{\operatorname{top}}\newcommand{\norm}[1]{\lVert #1\rVert}

\title{Forbidden Critical Exponents and Observation Budgets in Noisy Harmonic Prediction}
\author{Atsuo Sadahiro}
\date{12 December 2026}
\begin{document}\maketitle
\begin{abstract}
We study the vanishing of the worst-horizon minimax risk deficit at a deterministic noise saturation threshold for budgeted initial harmonic quadratures. With common diagonal ellipsoidal error scales and a positive saturation threshold, a finite library has rational critical exponent in $[1,2]$. Both fixed and horizon-announced sensing are quadratic when at most half of the coordinates are observed; fixed nonquadratic sensing requires at least the number of modes plus the full phase rank. For one spare observation the ordinary announced exponents are quantized, and in scalar phase rank the contact order has a sharp bound in terms of the spare budget. We prove two forbidden intervals for ordinary announced sensing in every finite phase rank using linear inequality repair of analytic sorting cells, and a third forbidden interval for fixed sensing via an even analytic splitting. A restricted equal-size library realizes exponent $8/5$ inside the second ordinary-budget gap. A lifting construction preserves full-observation exponents with arbitrarily many omissions. Mixed contact-order groups exhibit distinct fixed and announced exponents at the same threshold, with explicit leading coefficients for unequal error scales. We distinguish these results from unresolved higher-order classification questions. No unrestricted-measurement, stochastic-noise or recurrence assertion is made.
\end{abstract}
\section{Introduction and scope}
The question is not whether a deterministic harmonic trajectory exists or is stable, but how much information a restricted noisy initial record supplies about a future scalar readout. Earlier noiseless and noisy coordinate models \cite{phys,noise} quantify this distinction. In particular, the earlier noisy model yields fractional critical exponents and a variance-sublevel characterization. Here the aim is to constrain the possible exponents and their observation budgets. General recovery from inaccurate data and the linear optimal recovery of two centered hyperellipsoid constraints are established subjects \cite{fl,ef}; deterministic worst-case sensor selection with additional selection constraints has also been studied \cite{wang}. The recovery formula, semialgebraic growth \cite{bpr}, and linear inequality error bounds \cite{hoffman} below are background tools. The model-specific statements concern forbidden intervals, the number of spare coordinates needed to escape quadratic order, and exact realizations. Priority beyond the sources examined remains open.

We use a complete infinite-time phase closure, positive modal weights and frequencies, a nonempty finite library independent of measured values, and one common physical diagonal error library. An announced horizon can change the mask; it does not make the mask data-adaptive. An ordinary budget $k$ means all size-$k$ subsets. Each selection order has its own saturation threshold, except where equality is established. Table~\ref{tab:scope} summarizes the claims retained in this selected manuscript. The more delicate fourth-gap problem is not required for any proof here.
\begin{table}[ht]
\centering\small
\begin{tabular}{p{.36\linewidth}p{.55\linewidth}}\toprule
Scope & Necessary exponent restriction at a positive threshold\\\midrule
Either order, $k\le N$ & $\nu=2$\\
Fixed, full rank $r$, $k<N+r$ & $\nu=2$\\
Fixed, any rank & $\{1,3/2,5/3\}\cup(\Q\cap[7/4,2])$\\
Announced, any finite library & $\{1\}\cup(\Q\cap[3/2,2])$\\
Announced, ordinary budget & $\{1,3/2\}\cup(\Q\cap[5/3,2])$\\
Announced, ordinary $k=N+1$ & $\{2-1/m:m\in\mathbb N\}\cup\{2\}$\\
Scalar rank as in Theorem~\ref{th:scalar}, $s=k-N\ge1$ & $\{2-1/m:1\le m\le2s\}\cup\{2\}$\\\bottomrule
\end{tabular}
\caption{Restrictions, not assertions that every listed value is attainable for every model. Here $N$ is the number of modes.}\label{tab:scope}
\end{table}
\section{Model and profiles}
For $N\ge1$, let positive masses $m_j$ sum to one. The full phase closure $K$ is that of $\theta_j=\omega_j t$ modulo $\pi$, with $\omega_j>0$. Each point supplies a mass vector $p$ with coordinates $m_j\cos^2\theta_j,m_j\sin^2\theta_j$. Let $b_i^2=p_i$, so $\norm b=1$. A state $x$ has $\norm x\le1$. Mask $S$ observes $x_i+e_i$ with $\sum_{i\in S}q_i e_i^2\le\tau$, $q_i>0$ fixed across masks, $\tau>0$. Put $q_{Si}=q_i$ on $S$ and $0$ elsewhere, $A_S=\sum_i p_i q_{Si}$, and let $r_S$ be the infimum over all estimators of the supremum of squared readout error. The no-information risk is one. The deficit is $d_S=1-r_S$.
\begin{lemma}[Recovery and saturation]\label{lem:mom}
For each mask,
\begin{equation}\label{eq:rec}d_S=\max_{0\le u\le1}\left(1-\sum_i\frac{p_i}{1+u(q_{Si}/\tau-1)}\right).
\end{equation}
Use endpoint limits, omitting zero-mass terms. Define $a_i=q_{Si}/\tau-1$, $M=\sum p_i a_i$, $V=\sum p_i a_i^2$, $K_0=\max(1,\max_i q_{Si}/\tau)$. Then $d_S=0$ iff $A_S\le\tau$; for $M>0$,
\begin{equation}\label{eq:moment}\min(M/4,M^2/(8V))\le d_S\le\min(M,K_0M^2/(4V)).\end{equation}
If $M/V\to0$ and $K_0$ remains bounded, then $d_S\sim M^2/(4V)$.
\end{lemma}
\begin{proof}
Write $C=\operatorname{diag}(q_{Si}/\tau)$ and $B=(1-u)I+uC$. Minimize $Q=b^TB^{-1}b$. At an interior minimum $v=B^{-1}b$ satisfies $Q'=\norm v^2-v^TCv=0$; hence both quadratic norms equal $Q$. The opposite feasible zero-record states $\pm v/\sqrt Q$ give lower radius $\sqrt Q$. The linear estimator with coefficients $uCv$ on $S$ has error at most $(1-u)\norm v+u\sqrt{v^TCv}=\sqrt Q$. At $u=0$, the derivative condition gives $b^TCb\le1$ and the zero estimator suffices. At a finite minimizing $u=1$, $b$ is supported on observed coordinates; take $v=C^{-1}b$ there and zero elsewhere. The left derivative gives $\norm v^2\le v^TCv=Q$ and the direct observed readout suffices. An infinite endpoint cannot minimize. This establishes \eqref{eq:rec} also for nonlinear estimators. In particular $r_S=\max\{(b^Tx)^2:\norm x^2\le1,\ \sum_{i\in S}q_i x_i^2\le\tau\}$, using the same zero-record witnesses. For fixed $\tau>0$ this support representation is continuous in $b$ and invariant under coordinate sign changes. It gives a polynomial quantified description by taking $b_i\ge0$, $b_i^2=p_i$. The maximand equals $uM-u^2\sum p_i a_i^2/(1+ua_i)$. Its sign near zero and concavity give the saturation criterion. Test $u=\min(1/2,M/(4V))$ for the lower bound; use denominators at most $K_0$ for the upper bound. A maximizer with positive value satisfies $u\le K_0M/V$; if this tends to zero the denominators are uniformly $1+o(1)$ and the sharp equivalent follows by testing $M/(2V)$.
\end{proof}
The two orders are
\begin{align*}D_A&=\min_K\max_S d_S,& c_A&=\min_K\max_S A_S,\\D_F&=\max_S\min_K d_S,& c_F&=\max_S\min_K A_S.\end{align*}
These follow by complementing the risks; in particular $D_F\le D_A$, $c_F\le c_A$. Infima over the actual trajectory equal extrema on its closure by continuity (central support functions are continuous in $b$). With a positive threshold $c$, rescale the reciprocals and $\tau$ by $c$; then $\tau=1-\delta$. In either order the deficit is bounded below by a positive constant times $\delta^2$ using \eqref{eq:moment}, and above by $O(\delta)$ using a critical phase (for fixed selection, only threshold-maximizing masks matter near $c_F$). Full closure is a subtorus described by a full integer relation lattice; unit complex variables and monomial constraints give a compact semialgebraic domain. The mass map and quantified recovery formula preserve semialgebraicity by Tarski--Seidenberg. The one-variable semialgebraic growth theorem \cite{bpr} yields $D\sim C\delta^\nu$ with $C>0$ and $\nu\in\Q\cap[1,2]$.
\begin{lemma}[Fixed profile]\label{lem:fixed}
Normalize a fixed mask's positive threshold to one, let $g=A_S-1$, $V_0=\sum p_i(q_{Si}-1)^2$, and $P(s)=\max_{g\le s}V_0$. If $P(0)>0$, $D\sim\delta^2/(4P(0))$. If $P(s)=O(s)$, $D\asymp\delta$. If $P(s)\sim Hs^\alpha$, $0<\alpha<1$, then
\begin{equation}\label{eq:profile} D\sim \frac{((2-\alpha)/\alpha)^\alpha}{H(2-\alpha)^2}\,\delta^{2-\alpha}.\end{equation}
\end{lemma}
\begin{proof}
Here $M=(g+\delta)/(1-\delta)$ and $V=(V_0+2\delta g+\delta^2)/(1-\delta)^2$. Minimizing phases approach $g=0$ by compactness and \eqref{eq:moment}. If $P(0)>0$, a critical point maximizing $V_0$ gives the upper equivalent, and $D/M=O(\delta)$ at minimizing phases forces $M/V\to0$ by \eqref{eq:moment}, so $V\le P(0)+o(1)$ gives the lower. If $P=O(s)$, then $V=O(g+\delta)$ near criticality and \eqref{eq:moment} gives a linear lower bound, matched in order by the critical trial. In the fractional case, maximize $V_0$ on $g\le z\delta$, where $z>0$ is fixed. This gives upper coefficient $(1+z)^2/(4Hz^\alpha)$ using Lemma~\ref{lem:mom}. At minimizing phases $D/M=O(\delta^{1-\alpha})$ forces $M/V\to0$. The same bound $V\le (P(g)+2\delta g+\delta^2)/(1-\delta)^2$ excludes $g/\delta\to0$ or $\infty$: either would make $D/\delta^{2-\alpha}$ divergent. Thus minimization over $z>0$ gives the matching coefficient, at $z=\alpha/(2-\alpha)$.
\end{proof}
For a finite fixed library the smallest exponent among threshold-maximizing masks governs. We use $\asymp$ for two-sided bounds by model-dependent positive constants.
\begin{lemma}[Announced profile]\label{lem:ann}
Normalize $c_A=1$. Set $H(p)=\sum_{q_i\ne1}p_i$, $g_S=A_S-1$, $g=\max_Sg_S\ge0$. Uniformly in $p$ for small $\delta>0$,
\begin{equation}\label{eq:ann}\max_S d_S(p,1-\delta)\asymp \frac{(\delta+g)^2}{H+\delta}.\end{equation}
Let $P_H(s)=\max_{g\le s}H$. A positive $P_H(0)$ gives exponent 2; $P_H=O(s)$ gives exponent 1; $P_H\sim h s^\alpha$ with $0<\alpha<1$ gives $\nu_A=2-\alpha$.
\end{lemma}
\begin{proof}
Let $O_S$ be omitted mass with physical $q_i=1$. Then $g_S=\sum_{q_i\ne1}p_i(q_{Si}-1)-O_S$, $V_{0,S}=\sum_{q_i\ne1}p_i(q_{Si}-1)^2+O_S$. Consequently $g\le C H$ and for any unsaturated mask $O_S\le C H+\delta$. Its shifted moments have $V\le C'(H+\delta)$ and $V\ge c'H$ for small $\delta$, since every bad coordinate stays separated from the unit reciprocal even when omitted. For a maximizing $g_S=g$, $M=(g+\delta)/(1-\delta)$; both terms of the lower bound \eqref{eq:moment} imply the lower estimate. For the upper, if $H\ge\delta$ use the quadratic estimate; otherwise $d_S\le M\le C(g+\delta)$ and $H+\delta\le2(g+\delta)$. If $H=0$ identically, a support-covering mask exists at each phase and its deficit is exactly $\delta$. For the profile conclusions use a critical witness or a sublevel witness at $s=\delta$, and for the lower bound divide into $g\le\delta$, $\delta<g\le s_0$, and $g>s_0$. Semialgebraicity ensures a positive power equivalent for a nonzero vanishing profile.
\end{proof}
\section{Normal phase geometry and forbidden gaps}
\begin{lemma}[Transverse reduction]\label{lem:normal}
In the all-degenerate announced case ($H=0$ at every critical phase), the critical set is $H^{-1}(0)$. Its components are finitely many translates of connected subtori. On each nontrivial transverse chart there is a nonnegative isolated-zero germ $G$, a finite maximum of even analytic signed sums of squared sines of linear forms, and $H\asymp\norm z^2$. In the ordinary budget case,
\begin{equation}\label{eq:normal}G(z)=\topk_\ell\{a_i^2\sin^2 L_i(z)\}-E(z),\qquad E(z)=\sum_i m_i\sin^2 L_i(z),\quad \ell\le k-N,\end{equation}
where $a_i^2=q_im_i$ and $\topk_\ell$ sums the $\ell$ largest entries. The forms span the transverse dual. Global profiles have the order of the maximum of these finitely many local profiles.
\end{lemma}
\begin{proof}
If $H=0$, every positive coordinate has physical reciprocal one, hence $g\le0$; normalized threshold gives equality. Each bad quadrature vanishes on the critical set; there is at most one bad coordinate per pair. Its angle condition is a torus congruence, so integer normal form yields the stated finite components. In each component $C$, let $G_C$ denote the coordinates not identically zero there. They are good and $|G_C|\ge N$. At a generic point all have positive mass, and a threshold-achieving mask covers them. The covering sublibrary's gap depends only on the transverse variable $z$: pairs with both coordinates in $G_C$ contribute constant mass, and other pairs have a vanished coordinate with mass $m_i\sin^2 L_i(z)$, after interchanging sine and cosine if necessary. Covering the base support loses these masses from the good coordinates and recovers selected reciprocal scores; this gives \eqref{eq:normal} with $\ell=k-|G_C|$. For an arbitrary library the restricted maximum has the analogous signed sums. The bad-angle projection is injective transversely, giving $H\asymp\norm z^2$. At a fixed generic slice the other masks have strict negative gaps, so the restricted maximum equals the full maximum for small $z$, is nonnegative, and vanishes only at zero. At every nearby nongeneric tangential point the restricted maximum is a lower bound. Projection onto each compact component gives the upper profile bound; a fixed generic slice gives the lower. This avoids requiring a uniform strict mask separation along the entire component.
\end{proof}
\begin{theorem}[First gap, any finite library]\label{th:first}
For announced sensing at positive threshold, $\nu_A\in\{1\}\cup(\Q\cap[3/2,2])$.
\end{theorem}
\begin{proof}
A nondegenerate critical point gives 2. Otherwise use Lemma~\ref{lem:normal}. The homogeneous quadratic maximum is nonnegative. If positive on every nontrivial normal unit sphere, $P_H=O(s)$; if it has a zero unit ray, each analytic even branch has order at least four or is negative to second order there, giving $G(tv)=O(t^4)$ and $H\asymp t^2$. Thus $P_H(s)\ge c s^{1/2}$, and Lemma~\ref{lem:ann} excludes exponents strictly between one and $3/2$. A trivial normal space gives linear order.
\end{proof}
\begin{theorem}[Fixed gaps]\label{th:fixedgap}
At a positive threshold, fixed sensing with any finite library has $\nu_F\in\{1,3/2,5/3\}\cup(\Q\cap[7/4,2])$.
\end{theorem}
\begin{proof}
Treat a threshold-maximizing mask. If a critical phase has $V_0>0$, use Lemma~\ref{lem:fixed}. Otherwise at every critical phase all positive effective reciprocals equal one. Unit pairs contribute constants; every other pair has a zero quadrature there. Project onto their varying angles. The signed gap is even analytic, nonnegative with isolated zero in each projected chart, since zero gap implies zero variance. The variance is comparable to squared norm by spanning of the projected forms. If no mismatch remains, the order is linear. In a nontrivial chart split the positive and null directions of the quadratic part, $z=(e,y)$, and write
\[G(e,y)=e^TAe+Q_4(e,y)+Q_6(e,y)+O(\norm{(e,y)}^8),\]
with $A$ positive definite on its block. If there is no kernel, the order is linear. Otherwise the analytic implicit minimizer $e=\psi(y)$ is odd by uniqueness and evenness of $G$. Its leading term is $-A^{-1}b_3(y)/2$, $b_3=\partial_e Q_4(0,y)$, with remainder $O(\norm y^5)$. Local Hessian bounds and a bi-Lipschitz change of coordinates reduce the gap to $\norm{e-\psi(y)}^2+R(y)$ up to positive factors. The effective expansion is
\[R(y)=R_4(y)+R_6(y)+O(\norm y^8),\quad R_4=Q_4(0,y),\quad R_6=Q_6(0,y)-\tfrac14 b_3^TA^{-1}b_3.\]
For an empty positive block omit the correction. Nonnegativity gives $R_4\ge0$ and $R_6\ge0$ on the unit zero set $Z_4$ of $R_4$. If $R_4$ is positive definite, the worst radial order is four. If $R_6>0$ on nonempty $Z_4$, compactness gives a uniform sixth-order floor and a matching ray in $Z_4$. If $R_6=0$ at a point of $Z_4$, the corrected ray has order at least eight. With variance comparable to $\norm z^2$, a matching radial order $L$ implies $P(s)\asymp s^{2/L}$, hence $\nu=2-2/L$; an order-$L$ path alone gives $\nu\ge2-2/L$. These yield the restrictions, also over the finitely many projected components and masks. The argument uses classical analytic splitting and function-value growth (cf. \cite{gwoz}), not a splitting of a nonsmooth maximum.
\end{proof}
\begin{lemma}[Sorting repair]\label{lem:sort}
Let $B_i$ be odd real analytic germs and $E$ even analytic with $E(0)=0$. Suppose $G=\topk_\ell\{B_i^2\}-E\ge0$ locally. If the homogeneous quadratic term $G_2$ has a zero unit direction but no uniform quartic lower bound holds, there exist $v,w$, $\norm v=1$, such that $0\le G(tv+t^3w)=O(t^6)$.
\end{lemma}
\begin{proof}
Take $z_n=t_n(v+e_n)$, $t_n=\norm{z_n}\to0$, $\norm v=1$, $e_n\to0$, with $G(z_n)=o(t_n^4)$. Select a common sign and order cell along a subsequence. Signed consecutive amplitude differences and the last signed amplitude give finitely many odd inequalities $F_j\ge0$ with linear and cubic terms $b_j,c_j$. For active rows $b_j(v)=0$ we have
\[ b_j(e_n)+t_n^2c_j(v)\ge-o(t_n^2).\]
The fixed selected sum minus $E$ has quadratic and quartic terms $Q,R$, with $Q(v)=0$. For the cone $K_0=\{e:b_j(e)\ge0\text{ on active rows}\}$, the leading sign/order inequalities hold at $v+e$ for small $e\in K_0$. Thus $Q(v+e)\ge0$. Set $L(e)=dQ(v)[e]$, which is nonnegative on $K_0$. On $K_1=K_0\cap\ker L$, $Q(e)\ge0$ by the ray expansion. Hoffman's bound \cite{hoffman} repairs $e_n$ to $e'_n\in K_0$ within $O(t_n^2)$, then to $d'_n\in K_1$ within $O(L(e'_n))$. Since both are small, $Q(e'_n)\ge-O(\norm{e'_n}L(e'_n))$. The original Taylor expansion gives $Q(v+e_n)=O(t_n^2)$ and thus $Q(v+e'_n)=O(t_n^2)$. Using $Q(v+e'_n)=L(e'_n)+Q(e'_n)$ gives $L(e'_n)=O(t_n^2)$, hence $e_n$ is within $O(t_n^2)$ of $d'_n$. In particular $Q(e_n)\ge-o(t_n^2)$, so the original expansion implies $L(e_n/t_n^2)+R(v)\le o(1)$.

The finite linear system $b_j(w)+c_j(v)\ge0$ on active rows, $L(w)+R(v)\le0$ therefore has arbitrarily small simultaneous residuals. Farkas' lemma implies feasibility: an infeasible system would have a fixed strictly contradictory nonnegative combination. Along the resulting cubic path every active signed order inequality is violated by at most $O(t^5)$, and inactive inequalities hold. The signed amplitudes are $O(t)$ and are nonnegative and ordered up to $O(t^5)$. Squaring changes the ordering value error to $O(t^6)$ (a finite chain bounds every pair difference). Thus the maximum differs from the selected sum by at most $O(t^6)$, without requiring exact cell membership. It follows that $G(tv+t^3w)=t^4[L(w)+R(v)]+O(t^6)$. Nonnegativity and the last inequality force the quartic coefficient to vanish. This covers ties and zero forms as well.
\end{proof}
\begin{lemma}[Quartic radial coefficient]\label{lem:quartic}
Assume the structural hypotheses of Lemma~\ref{lem:sort} ($G$ is a locally nonnegative sorted maximum with odd score amplitudes and even $E$), without assuming failure of the quartic floor. Let $h$ be any positive definite quadratic form and assume the unit set $Z=\{v:h(v)=1,\ G_2(v)=0\}$ is nonempty. Write the selected-branch expansion as $Q_S+R_S+O(\norm z^6)$ with homogeneous degrees two and four. Then
\begin{align*}
\kappa&=\lim_{t\downarrow0}t^{-4}\min_{h(z)=t^2}G(z)\\
&=\min_{v\in Z,\ w\in\R^r}\ \max_{S:Q_S(v)=0}\bigl(dQ_S(v)[w]+R_S(v)\bigr).
\end{align*}
The minimum is attained and $\kappa\ge0$. For fixed $v$, the inner minimization is a finite linear program, although the direction $v$ still requires optimization. A positive $\kappa$ is equivalent to a uniform quartic lower bound in this chart.
\end{lemma}
\begin{proof}
All size-$\ell$ selected branches are included. As $G_2(v)=0$, inactive branches have strictly negative quadratic value, and the Taylor coefficient of $G(tv+t^3w)/t^4$ is exactly the displayed maximum. The path has $h$-radius $t(1+O(t^2))$, strictly increasing near zero, so reparametrizing it to exact radius leaves this coefficient unchanged. This bounds the radial limsup by every displayed maximum. A zero quadratic ray gives a bounded radial minimum. Take a sequence attaining its liminf $\lambda\ge0$ and use a fixed sign/order cell as in Lemma~\ref{lem:sort}, now with $t_n=\sqrt{h(z_n)}$. The two Hoffman repairs use only $G(z_n)=O(t_n^4)$, so again $Q(e_n)\ge-o(t_n^2)$. The final inequality now reads $L(e_n/t_n^2)+R(v)\le\lambda+o(1)$. Farkas' lemma supplies a finite $w$ with the same active ordering constraints and $L(w)+R(v)\le\lambda$. The value error of the selected branch remains $O(t^6)$, so the displayed maximum at $(v,w)$ is at most $\lambda$. Together with the limsup bound this proves the equality, existence and attainment. The quartic-floor equivalence follows from the limit and positive definiteness of $h$.
\end{proof}
\paragraph{Finite dual certificate at a specified direction.}
Fix $v\in Z$ and write $\mathcal I(v)=\{S:Q_S(v)=0\}$ and $\ell_S=dQ_S(v)$. The inner value in Lemma~\ref{lem:quartic} has the equivalent dual expression
\[
\min_w\max_{S\in\mathcal I(v)}(\ell_S[w]+R_S(v))
=\max\left\{\sum_{S\in\mathcal I(v)}\lambda_S R_S(v):
\lambda_S\ge0,\ \sum_S\lambda_S=1,\ \sum_S\lambda_S\ell_S=0\right\}.
\]
The primal epigraph LP is feasible and bounded below by zero by local nonnegativity along each cubic path. Finite-dimensional LP duality gives equality and attainment. Equivalently, a feasible probability mixture provides a lower certificate for every $w$, and a correction attaining that same value certifies optimality. Each active covector satisfies $\ell_S[v]=2Q_S(v)=0$. Hence the rank of the dual equality system is at most $r$ (one normalization and at most $r-1$ tangent constraints), and an optimal vertex mixture with at most $r$ nonzero weights exists. The direction optimization remains separate; a certificate at one $v$ is not a global certificate for $\kappa$ without a bound valid on all of $Z$. This is a standard LP-duality consequence of the radial reduction, not a new duality theorem.

For the announced profile of Lemma~\ref{lem:normal}, take $h$ to be the positive definite quadratic leading term of $H$. In a chart with $\kappa>0$, the local profile satisfies $\max_{G\le s}H\sim\kappa^{-1/2}\sqrt{s}$. Indeed $H=h+O(h^2)$, the radial minimum is $\kappa t^4(1+o(1))$, and its minimizing points supply the reverse bound. If every critical chart is quadratic or has a positive quartic floor, and at least one is quartic, the global $P_H$ has coefficient $\max\kappa^{-1/2}$ over quartic charts. This follows from the same upper and generic-slice lower comparisons in Lemma~\ref{lem:normal}. It is a coefficient of the mass profile, not in general the sharp coefficient of $D_A$; the two-sided moment estimates need not have the same constants for different active masks.
\begin{theorem}[Ordinary budgets, any rank]\label{th:ordinary}
Ordinary announced selection has $\nu_A\in\{1,3/2\}\cup(\Q\cap[5/3,2])$ at a positive threshold.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:normal} and the first-gap argument. If a zero quadratic ray exists, $G=O(t^4)$ on it. If all components have uniform quartic lower bounds, the profile has order $s^{1/2}$ and $\nu_A=3/2$. Otherwise Lemma~\ref{lem:sort} supplies a sixth-order path with $H\asymp t^2$. Then $P_H(s)\ge c s^{1/3}$ and $\nu_A\ge5/3$. The nondegenerate and positive quadratic cases were treated above. The proof uses actual sorting of coordinate scores, not an arbitrary maximum of even functions.
\end{proof}
\section{A restricted-library realization inside the second gap}
\begin{theorem}\label{th:counter}
There exists a 24-mode harmonic system with two independent base frequencies, common positive physical noise reciprocals and three masks of size 32 out of 48, having $c_A=1$ and $\nu_A=8/5$. If all size-32 masks are instead allowed for the same system, both orders have threshold one and linear exponent.
\end{theorem}
\begin{proof}
Let $X=\sin^2\theta$, $Y=\sin^2\phi$, $J=X\sin(2\theta)\sin(2\phi)$, and
\[f_1=Y-X^2,\quad f_2=X^2-Y+X^3+J,\quad f_3=X^2-Y+X^3-J,\quad F=\max_s f_s.\]
Then $F\ge|Y-X^2|$, $2F\ge X^3+|J|$, so $F$ has a unique zero on the base torus modulo $\pi$. Near zero, $F\ge c(X+Y)^{5/2}$. Indeed, outside $X^2/2\le Y\le2X^2$ the difference term controls the bound; inside that region $|J|=4X\sqrt{X(1-X)Y(1-Y)}\asymp X^{5/2}$. Along $Y=X^2$ we have $F\sim4X^{5/2}$. Each $f_s$ has the expansion $\sum_l h_{sl}\sin^2(l_1\theta+l_2\phi)$ with the following coefficients (by elementary trigonometric identities):
\begin{center}\small\begin{tabular}{rrrrr}\toprule
$l_1$&$l_2$&$h_{1l}$&$h_{2l}$&$h_{3l}$\\\midrule
0&1&1&-1&-1\\
1&-1&0&$-1/2$&$1/2$\\
1&0&-1&$31/16$&$31/16$\\
1&1&0&$1/2$&$-1/2$\\
2&-1&0&$1/4$&$-1/4$\\
2&0&$1/4$&$-5/8$&$-5/8$\\
2&1&0&$-1/4$&$1/4$\\
3&0&0&$1/16$&$1/16$\\\bottomrule\end{tabular}\end{center}
For each row take three copies of frequency $|l_1+l_2\sqrt2|$ with mass $1/24$ each, $q_{\cos}=1$ and $q_{\sin}=3+24\gamma h_{sl}$ on copy $s$, $\gamma=2/141$. These reciprocals lie strictly between 2 and 4 on the sine coordinates. Mask $S_s$ measures all 24 cosines and only copy $s$'s eight sines. Summing the triples gives $A_{S_s}=1+\gamma f_s$, $g=\gamma F$ and $H=\tfrac18\sum_l\sin^2(l_1\theta+l_2\phi)\asymp X+Y$. Both coordinate basis frequencies occur and the bases are rationally independent, so the closure is the full base torus. Hence $P_H(s)\asymp s^{2/5}$ and Lemma~\ref{lem:ann} proves the exponent. For the ordinary library select a mixed mask taking in each row a sine with maximum $h_{sl}$. All these coefficients are nonnegative, including $1$ and $31/16$ for the basis directions. Thus this mask has $A-1\ge cH$ everywhere. At the origin no mask exceeds one. Its own variance is $O(H)$, so Lemma~\ref{lem:fixed} gives a linear lower bound for $D_F$; $D_A=O(\delta)$ by the critical phase. Both orders are therefore linear. The restricted construction is not an ordinary-budget counterexample.
\end{proof}
The exact leading restricted coefficient is preserved in the U03 research archive; the exponent proof above is sufficient to distinguish the two library classes.
\section{Observation-budget obstructions and sharp scalar bounds}
\begin{theorem}[Half-coordinate threshold]\label{th:half}
For either order, a finite library with masks of size at most $k\le N$ and a positive saturation threshold has exponent 2.
\end{theorem}
\begin{proof}
Normalize the relevant threshold. For announced sensing suppose every critical phase has $H=0$; otherwise the result follows from Lemma~\ref{lem:ann}. At such a phase every positive coordinate has physical reciprocal one. Every mode contributes at least one positive coordinate, so a threshold-achieving mask needs at least $N$ observations. If $k=N$, exactly one coordinate of each mode is positive and the support mask is unique. A small nonzero time translation of this phase along the positive-frequency flow creates positive mass in every previously zero coordinate. The support mask then loses mass, and all other masks retain their strict gaps by finiteness and continuity. This contradicts the threshold. For a fixed mask the same support argument applies if $V_0=0$ at a critical phase. Thus all threshold-maximizing fixed masks are quadratic, and the finite maximum is quadratic.
\end{proof}
\begin{theorem}[Full phase rank]\label{th:rank}
For fixed selection, if the full phase rank is $r$ and the threshold is positive, a nonquadratic exponent requires $k\ge N+r$.
\end{theorem}
\begin{proof}
Choose a nonquadratic threshold-maximizing mask, normalize its threshold, and take a critical phase where $V_0=0$. Every mode has a positive observed unit coordinate. Let $J$ count pairs with both effective reciprocals one and $P$ count nonunit pairs whose second effective reciprocal exceeds one. Then $N+J+P\le k$. In full phase coordinates the gap of nonunit pairs is a signed sum of squared sines. On the common kernel of the $P$ positive forms, every negative form must vanish by local nonnegativity. Thus the nonunit forms lie in the span of the positive ones; adding $J$ unit-pair forms increases rank by at most $J$. All forms span the full phase rank, so $r\le P+J\le k-N$.
\end{proof}
\begin{theorem}[One spare coordinate]\label{th:one}
For ordinary $k=N+1$ with $N\ge2$, announced sensing at a positive threshold has $\nu_A\in\{2-1/m:m\in\mathbb N\}\cup\{2\}$ in arbitrary phase rank.
\end{theorem}
\begin{proof}
In the nondegenerate case the order is quadratic. Otherwise Lemma~\ref{lem:normal} gives $\ell\le1$; $\ell=0$ is impossible for a nontrivial isolated-zero gap $-E$. A globally all-unit library at normalized threshold one would require full coverage at a phase with every coordinate positive, impossible for $k<2N$. For $\ell=1$ set $R=\max_i a_i|\sin L_i(z)|$. For small $t$, the local cap $R\le t$ is the bounded slab polytope $|L_i(z)|\le\arcsin(t/a_i)$ (within a small chart). $E$ is convex there. A maximum occurs at a vertex, specified by a signed independent set of active rows. The finitely many candidate vertices are odd analytic in $t$; feasibility and ordering of their even analytic $E$ values stabilize as $t\downarrow0$. Hence $f(t)=t^2-\max E$ is positive and even analytic. A maximizing vertex attains $R=t$ and has norm comparable to $t$, since the forms span and the cap is full-dimensional. The order is $2m$, and $G(z)\ge f(R(z))$ with a matching cap witness gives the profile exponent $1/m$. Take the largest contact order over finitely many components. Lemma~\ref{lem:ann} concludes the proof.
\end{proof}
\begin{lemma}[Signed moments]\label{lem:signed}
If a nonzero locally nonnegative scalar sum $g(t)=\sum_j b_j\sin^2(l_jt)$ has nonzero real rates and at most $P$ positive terms, its first nonzero Taylor term has degree $2m$ with $m\le2P$.
\end{lemma}
\begin{proof}
Group squared rates $\lambda_j=l_j^2>0$ and delete cancellations. Let $a_1,\ldots,a_p$ be the distinct positive coefficient atoms, $p\le P$. The signed moments $\mu_n=\sum b_j\lambda_j^n$ determine the Taylor coefficients, $(-1)^{n+1}2^{2n-1}\mu_n/(2n)!$. If the first $2p$ moments vanish, integrate the monic polynomial $\lambda\prod_{i=1}^p(\lambda-a_i)^2$ against the signed atoms. It vanishes on positive atoms and is nonnegative on all atoms; hence $\mu_{2p+1}\le0$. Strict negativity contradicts local nonnegativity. Equality forces negative atoms to be supported on positive locations, and Vandermonde invertibility of the first $p$ moments forces all grouped coefficients to vanish, contradiction.
\end{proof}
\begin{theorem}[Sharp scalar spare budget]\label{th:scalar}
For full-rank-one fixed sensing, or ordinary announced sensing with all relevant positive transverse ranks one, put $s=k-N\ge1$. The exponent lies in $\{2-1/m:1\le m\le2s\}\cup\{2\}$. For every integer $m\ge2$ the minimum spare count within these classes is $\lceil m/2\rceil$, attained at equal fixed and announced thresholds and coefficients.
\end{theorem}
\begin{proof}
For fixed sensing the nonunit sum in Theorem~\ref{th:rank} has at most $s$ positive terms, and variance comparable to squared scalar angle unless there is no mismatch. If the gap is identically zero with a mismatch, some critical phase has positive variance, giving quadratic order. For ordinary rank-one transverse charts the even analytic score order stabilizes, leaving one signed sum with at most $\ell\le s$ positive terms and isolated zero. Apply Lemma~\ref{lem:signed} and the profiles; the linear and quadratic endpoints are already covered.

To attain the bound take $N=m$, frequencies $j\omega_0$ for $1\le j\le m$, and
\[ h_j=(-1)^{j+1}4^{1-m}\binom{2m}{m-j},\quad \gamma=(\sum_j|h_j|)^{-1},\quad m_j=\gamma|h_j|.\]
The binomial identity gives $\sum_j h_j\sin^2(j\theta)=\sin^{2m}\theta$. Use cosine reciprocals one, sine reciprocals two at odd $j$ and a sufficiently small positive $\varepsilon$ at even $j$. Let $S_0$ contain all cosines and all odd sines, with $k=m+\lceil m/2\rceil$. With $x=\sin^2\theta$, $g_{S_0}=\gamma x^m$, $V_0=vx+O(x^2)$, $v=\sum m_jj^2>0$. The origin gives both thresholds one. Lemma~\ref{lem:fixed} gives $C=m^2[\gamma(2m-1)]^{1/m}/[(2m-1)^2v]$. For small $x>0$, the included scores exceed all omitted ones by at least a positive multiple of $x$ (use the leading $j^2x$ sine terms). Choose $\delta=(2m-1)\gamma x^m$. All alternate masks then saturate by a single-exchange loss, so $D_{S_0}\le D_F\le D_A\le d_{S_0}(x,1-\delta)\sim C\delta^{2-1/m}$. This proves sharpness and equal equivalents. The budget lower bound is within the stated scalar classes, not unrestricted higher rank.
\end{proof}
\section{An exponent-preserving lift}
\begin{theorem}\label{th:lift}
Any full-observation harmonic model with positive threshold and exponent $\nu_0$ can be lifted to an ordinary budget with any prescribed positive number $d$ of omissions. For $\lambda\in(0,1)$, a partition $d=a_1+\cdots+a_r$ into positive integers yields $N=N_0+d+r$ modes and $k=2N-d$, equal thresholds one and both exponents $\nu_0$. If $1<\nu_0\le2$, both coefficients equal the original coefficient times $\lambda^{1-\nu_0}$.
\end{theorem}
\begin{proof}
Normalize the original threshold, and give its modes total mass $\lambda$. Add $r$ independent base frequencies, independent also of the original ones. In group $j$ add $a_j+1$ synchronous modes of equal individual mass $b_j>0$ with $\sum_j(a_j+1)b_j=1-\lambda$. Cosine reciprocals are one; one sine has reciprocal $a_j+2$, the others arbitrary positive reciprocals. $S_0$ omits these $d$ latter sines. With $x_j=\sin^2\phi_j$, the exact gap and variance are
\[g_L=\lambda g_0+\sum b_j x_j,\qquad V_L=\lambda V_0+\sum [(a_j+1)^2+a_j]b_j x_j.\]
At $x_j=0$ omitted coordinates have zero mass, and $S_0$ dominates all masks on that slice by monotonicity of \eqref{eq:rec}. A base critical phase gives equal thresholds one. The slice profile $P_{\rm sl}(s)=\lambda P_0(s/\lambda)$ and lifted profile obey $P_{\rm sl}\le P_L\le P_{\rm sl}+s\max_j[(a_j+1)^2+a_j]$. The corresponding deficits sandwich $D_L\le D_F\le D_A\le D_{\rm sl}$, with $D_{\rm sl}$ the worst deficit of $S_0$ on the slice. For a quadratic exponent the profile's positive limit scales by $\lambda$; for fractional order its coefficient scales by $\lambda^{1-\alpha}$. Lemma~\ref{lem:fixed} gives the stated coefficient factor for both. For a linear exponent both profiles are $O(s)$ and the sandwich yields the same order, not necessarily the same coefficient.
\end{proof}
The fraction $(2N_0+d+2r)/(2N_0+2d+2r)$ tends to $1/2$ from above for fixed $r$ and increasing $d$. Theorem~\ref{th:half} makes this a sharp infimum for nonquadratic exponents across distinct models. It does not give a uniform parameter result for a fixed system.
\section{Different contact orders at a shared threshold}
\begin{theorem}[Mixed orders and unequal error scales]\label{th:mixed}
For any finite list $m_b\ge2$ of integers, let $d$ be its length, $N=\sum_bm_b$, and use $N$ modes with equal masses $1/N$, frequencies $j\omega_b$ for independent positive bases $\omega_b$ and $1\le j\le m_b$. Put
\begin{align*}h_{bj}&=(-1)^{j+1}4^{1-m_b}\binom{2m_b}{m_b-j},&\gamma_b&=-1/(Nh_{b2}),\\
v_b&=N\gamma_b^2\sum_j j^2h_{bj}^2,&L_b&=\min_{j\ne2}(1+N\gamma_b h_{bj})j^2.\end{align*}
All cosine reciprocals are one; sine reciprocals are $1+N\gamma_b h_{bj}$ except $j=2$, whose physical reciprocal is $\varepsilon_b>0$. Suppose $4\varepsilon_b<L_b$ for each $b$, and use the ordinary budget $k=2N-d$. Then $c_A=c_F=1$. Writing $p=\min m_b$, $M=\max m_b$, $I=\{b:m_b=p\}$, $n_p=|I|$, $G=n_p\gamma_p$ and $V_{\rm eff}=n_pv_p+\sum_{b\notin I}L_pv_b/(4\varepsilon_b)$, one has
\begin{align}D_A&\sim \frac{p^2[(2p-1)G]^{1/p}}{(2p-1)^2 V_{\rm eff}}\,\delta^{2-1/p},\label{eq:CA}\\D_F&\sim \frac{(2M-1)^{1/M}}{H_F(2-1/M)^2}\,\delta^{2-1/M},\quad
H_F=\left(\sum_{m_b=M}v_b^{M/(M-1)}\gamma_b^{-1/(M-1)}\right)^{(M-1)/M}.\label{eq:CF}\end{align}
The subscripts $p$ refer to the common parameters of groups of order $p$. The limits hold for fixed positive $\varepsilon_b$.
\end{theorem}
\begin{proof}
The unique most negative Fourier coefficient is $h_{b2}$ (negative even-index magnitudes decrease); all nonexceptional reciprocals are positive. Let $x_b=\sin^2\theta_b$ and let $S_0$ omit the exceptional sine of each group. Independently variable $x_b\in[0,1]$ give $g_0=\sum_b\gamma_bx_b^{m_b}\ge0$ and $V_0=\sum_bv_bx_b+O((\sum_bx_b)^2)$. The all-zero angle yields both thresholds one. Any alternative fixed mask missing a cosine has $A<1$ at zero. If it misses a nonexceptional sine in group $b$, set other phases to zero and take small $x_b>0$. Its net loss is at least $(L_b-4\varepsilon_b)x_b/N+O(x_b^2)$, dominating $g_0$. Thus its fixed threshold is strictly below one. Only $S_0$ contributes near $c_F$. Its profile is dominated by the largest-order groups; H\"older's inequality maximizes the linear variance under $\sum_{m_b=M}\gamma_b x_b^M\le s$, giving $H_F s^{1/M}$, while smaller orders contribute $o(s^{1/M})$. Formula \eqref{eq:CF} follows from \eqref{eq:profile}.

For announced sensing, $H\asymp R=\max x_b$ near zero, since each first sine is bad. We have $g_A\ge c R^p$. To see this, pick a minimal-order group $b_*$. If $x_{b_*}\ge e_{\min}R/q_{b_*1}$ with $e_{\min}=\min\varepsilon_b$, its gap contributes at least order $R^p$. Otherwise a swap of its first sine with the exceptional sine in a maximal-$R$ group gains at least $e_{\min}R/N$ for $R\le1/2$. The strict cone vector $y^0_b=1/(4\varepsilon_b)$ makes every included sine leading score exceed every omitted one, since $L_b y^0_b>1$. Along $x_b=x y^0_b$ for small $x$, $S_0$ maximizes $A$, $g_A=O(x^p)$ and $H\asymp x$. The profile lemma gives exponent $2-1/p$.

For a minimizing phase, \eqref{eq:ann} and $g_A\ge c R^p$ imply $R\asymp\delta^{1/p}$ and $g_A=O(\delta)$: the upper risk order forces $R+\delta\ge c'\delta^{1/p}$ and then bounds $R^{2p-1}$ by a constant times $\delta^{2-1/p}$. Any limit $y$ of $x/\delta^{1/p}$ is nonzero and lies in the closed cone
\[\mathcal C=\{y\ge0:L_b y_b\ge4\varepsilon_j y_j\ \text{for every }b,j\}.\]
A strict violation would give a swap gain of order $\delta^{1/p}$, contradicting $g_A=O(\delta)$. In particular the limiting cone cannot have all minimal-order coordinates zero unless $y=0$. For $S_0$, the small-moment equivalent gives the lower coefficient
\[\inf_{0\ne y\in\mathcal C}\frac{(1+\sum_{b\in I}\gamma_p y_b^p)^2}{4\sum_b v_b y_b}.\]
Conversely for any strictly feasible $y$, taking $x_b=\delta^{1/p}y_b$ saturates every alternative mask by its loss of order $\delta^{1/p}$, while $S_0$ is above threshold by $O(\delta)$. Strict cone points are dense by addition of a small multiple of $y^0$, so this infimum is the sharp coefficient. On the shape constraint $\sum_{I}\gamma_p y_b^p\le1$, put $a=G^{-1/p}$. Power mean gives $\sum_I y_b\le n_p a$ and $\min_I y_b\le a$. Every higher-order group obeys $y_b\le L_p a/(4\varepsilon_b)$ by the cone. Equality in the variance objective is achieved at $y_b=a$ for $b\in I$, $y_b=L_p a/(4\varepsilon_b)$ otherwise: each included slope is at least $L_p a$ and omitted slopes at most $L_p a$. Thus the maximum variance on the shape set is $a V_{\rm eff}$. Radial minimization of $(1+z)^2/z^{1/p}$ occurs at $z=1/(2p-1)$, giving \eqref{eq:CA}. This proof does not interchange the $\delta\downarrow0$ limit with a vanishing physical reciprocal.
\end{proof}
For example $(m_1,m_2)=(2,3)$ has five modes, eight observed coordinates, and exponents $3/2$ and $5/3$ at the same threshold. Here $G=4/5$, $v_2=4$ for an order-two group, $v_3=21/10$ for order three, and $L_p=5$. Hence $C_A=4\sqrt{12/5}/(9[4+21/(8\varepsilon_2)])$, where $\varepsilon_2$ is the exceptional reciprocal in the second (order-three) group. It is about $0.01496805$ for $\varepsilon_2=1/16$, and $0.00400308$ for $\varepsilon_2=1/64$. Changing only the order-two reciprocal does not affect this leading coefficient. No finite-margin monotonicity law follows from this asymptotic observation.
\section{Limitations and reproducibility}
The restriction $1<\nu<3/2$ is universal in this finite common-scale harmonic model, but the restricted-library example shows that additional exclusions require the actual structure of the ordinary cardinality family. We do not assert a complete spectrum, the general higher-rank third gap for ordinary sensing, or a general exclusion or realization of $16/9$. Sharper conditional exclusions and two-spare cap results investigated in U07--U17 remain in the research archive rather than in the claims of this manuscript. Likewise, no general minimum spare count for higher rank, time-window recurrence rate, data-adaptive policy result, or global finite-margin optimization is established here.

The research archive preserves exact-rational checks of Fourier coefficients, moment identities, exchange inequalities and phasewise bounds, including the U19 unequal-scale audit. U20 independently reconstructs the restricted-library Fourier identities and checks positive reciprocal scales and the unrestricted mixed-mask comparison. U21 rereads the selected proofs, strengthens the sorting argument to the quartic radial coefficient, and tests this reduction on synthetic sorting germs and ordinary harmonic families. U22 clarifies the hypotheses of that lemma and supplies a sparse finite dual certificate at a specified direction, with exact rational primal-dual consistency checks on synthetic sorting germs. The new profile coefficient is not asserted as a general announced-risk coefficient. These finite checks do not replace the analytic proofs or constitute independent expert review. The research archive records source hashes and deterministic replay scripts; the U18 replay timeout reported in U19 remains unresolved. Only the immediate parent replay is repeated during the final preparation step. The mathematical arguments, computational checks and text were developed primarily with OpenAI ChatGPT under human direction, with Python used for finite exact-rational checks. The contributor's understanding and other declarations are to be stated separately in the submission metadata. No external peer review or formal verification is claimed.

\end{document}